\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{728b8614f5a1a647b027ce849da0a20bf72d1d38b192339bb042820d33100fdb}

\newcommand{\N}{\mathbb N}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Ft}{\mathbb F_2}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}

\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\Cst}{C_{\ast}}
\newcommand{\Msg}[2]{\mathrm{Msg}_{#1}(#2)}
\newcommand{\SI}[1]{#1^{P\times C\times C}}
\newcommand{\Odd}[1]{O_{#1}}
\newcommand{\side}[1]{s_{#1}}
\DeclareMathOperator{\cyc}{cyc}
\newcommand{\qb}{\mathsf c}
\newcommand{\bc}{\beta}
\newcommand{\Bil}[1]{B_{#1}}
\newcommand{\piv}[1]{p_{#1}}
\newcommand{\rep}[1]{R_{#1}}
\newcommand{\res}[2]{#1|_{O_{#2}}}
\newcommand{\evr}[1]{#1|_{\mathrm{ev}}}
\newcommand{\ecl}[1]{P_{#1}}
\newcommand{\opr}{\omega}
\newcommand{\chr}{\chi}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\kv}[2]{K_{#1,#2}}
\newcommand{\rowv}[1]{r_{#1}}
\DeclareMathOperator{\IR}{IR}
\DeclareMathOperator{\maj}{maj}
\newcommand{\lc}{\lambda}
\DeclareMathOperator{\Sel}{Sel}
\newcommand{\SelMap}[1]{\Phi_{#1}}
\newcommand{\Ehat}{\widehat E}
\newcommand{\Emaj}{E_{\mathrm{maj}}}
\newcommand{\logt}{\log_2}
\newcommand{\mlen}{m}
\newcommand{\llin}{\ell_{\mathrm{lin}}}

\title{Logarithmic-length quadratic index codes with coded side information and an exponential vector-linear lower bound}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Quadratic index codes with coded side information}

\hypersetup{
  pdftitle={Logarithmic-length quadratic index codes with coded side information and an exponential vector-linear lower bound},
  pdfauthor={Yifeng Li},
  pdfsubject={For every odd d = 2k+1 we construct an index coding instance with u = 2\textasciicircum d receivers and du message coordinates, in which each receiver demands one coordinate and knows, block by block, selected coordinates and differences of pairs of coordinates. A binary quadratic encoder broadcasts d+1 bits, and each receiver decodes by adding a linear function of the broadcast to a quadratic function of its side information. Over every field F, finite or infinite, every decodable F-linear encoder of b jointly encoded copies needs at least b 2\textasciicircum(k+1)/d symbols, even with arbitrary decoders, and b 2\textasciicircum(k+1) symbols suffice. For b >= 1 the least such length, divided by the length b(d+1) of the quadratic broadcast of b copies, is at least 2\textasciicircum(k+1)/(d(d+1)) = sqrt(2u)/(log\_2 u (log\_2 u + 1)), of order sqrt(u)/(ln u)\textasciicircum 2, and every decodable linear encoder of one copy is longer than d+1 when k >= 7. A ratio bound on the confusion graph, proved by Fourier analysis on the Boolean cube, shows that every decodable map of one binary copy into a finite set A satisfies 2\textasciicircum(k+1) + d <= d |A|. The least number of bits of a decodable map of one binary copy lies between log\_2(1 + 2\textasciicircum(k+1)/d) and d+1; for d = 3 it is two. All results of this paper are formalised in Lean 4.},
  pdfkeywords={index coding, coded side information, quadratic codes, linear codes, Fourier analysis on the Boolean cube, ratio bound, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For every odd $d=2k+1$ we construct an index coding instance with $u=2^d$ receivers and $du$
message coordinates, in which each receiver demands one coordinate and knows, block by block,
selected coordinates and differences of pairs of coordinates. A binary quadratic encoder broadcasts
$d+1$ bits, and each receiver decodes by adding a linear function of the broadcast to a quadratic
function of its side information. Over every field $F$, finite or infinite, every decodable
$F$-linear encoder of $b$ jointly encoded copies needs at least $b2^{k+1}/d$ symbols, even with
arbitrary decoders, and $b2^{k+1}$ symbols suffice. For $b\ge1$ the least such length, divided by
the length $b(d+1)$ of the quadratic broadcast of $b$ copies, is at least
$2^{k+1}/(d(d+1))=\sqrt{2u}/(\logt u\,(\logt u+1))$, of order $\sqrt u/(\ln u)^2$, and every decodable
linear encoder of one copy is longer than $d+1$ when $k\ge7$. A ratio bound on
the confusion graph, proved by Fourier analysis on the Boolean cube, shows that every decodable map
of one binary copy into a finite set $A$ satisfies $2^{k+1}+d\le d\card A$. The least number of bits
of a decodable map of one binary copy lies between $\logt(1+2^{k+1}/d)$ and $d+1$; for $d=3$ it is two. All results
of this paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

In index coding a sender broadcasts one word to receivers that each demand part of a message and
already hold some information about it. In the model of Bar-Yossef, Birk, Jayram and Kol the
receivers hold message bits; these authors conjectured that the minrank over $\Ft$ of the
side-information graph characterises the optimal length, and proved that it is the optimal length
of linear codes \cite[abstract]{BarYossefBirkJayramKol2006}. In index coding with coded side information,
introduced by Shum, Dai and Sung \cite{ShumDaiSung2012} as Lee, Dimakis and Heath report
\cite[p.~2]{LeeDimakisHeath2015}, the receivers hold linear functions of the message. This paper
measures the cost of restricting the encoder to linear operations on a family of such instances, in
which the receivers hold message coordinates and differences of two coordinates.

\paragraph{The quadratic broadcast.} Let $k\in\N$ and $d=2k+1$. The receivers are the $u=2^d$ points
$y\in\Ft^C$, where $C=\Zm d$, the message has a block $z_x=(z_{x,i})_{i\in C}$ for each point $x$, and
$y$ demands $z_{y,0}$ (\cref{def:instance}). On the block $x$ the receiver $y$ knows the coordinates
$z_{x,i}$ for which $x$ and $y$ differ somewhere on the odd offsets $\Odd i=\{i+1+2t:0\le t<k\}$,
and the differences of the other coordinates. Over $\Ft$ it thus knows $z_x$ up to a multiple of the
vector $v(x,y)$ of the indicators that $x$ and $y$ agree on $\Odd i$, and on its own block, where
$v(y,y)$ has all entries $1$, the unknown multiple is the demand (\cref{lem:kernel}(c)). The
construction achieves simultaneous decoding by arranging that a receiver-dependent combination of
broadcast bits is invariant under the unknown shifts of every foreign block and detects the shift of
the receiver's own block. The cycle form $\cyc(c,w)=\sum_{i\in C}c_iw_iw_{i+1}$ provides this: by the
identity of \cref{prop:odd-cycle}, whose proof uses that $d$ is odd, over $\Ft$ it changes under the shift of $w$
along $\opr(c)$, the vector of products of $c$ over the odd offsets, by the product of all entries of
$c$, and for $c=a(x,y)$ the shift is along $v(x,y)$ and the product is the indicator of $x=y$
(\cref{sec:quad}). As $a(x,y)$ is affine in $y$, the sum of these forms over all blocks is a
combination of $d+1$ quadratic forms. This gives part~(Q) of \cref{thm:main}: the broadcast $\qb$ has
$d+1$ bits, each a quadratic form, and each demand is a linear form in the broadcast plus cycle forms
of a linear image of the side information.

\paragraph{Lower bounds.} By part~(L) of \cref{thm:main}, over every field $F$, finite or infinite,
every decodable $F$-linear map $E\colon\Msg k{F^b}\to F^\ell$ on $b$ copies satisfies
$b\,2^{k+1}\le d\ell$; the map may mix all copies and the decoder is arbitrary. For a linear
encoder an arbitrary decoder gives nothing more: $E$ is decodable if and only if every receiver $y$
has an $F$-linear decoder that maps the pair of its side information $\side y(z)$
(\cref{def:instance}(d)) and $E(z)$ to $z_{y,0}$
for all $z$, since the kernel of $z\mapsto(\side y(z),E(z))$ lies in that of the demand, so the demand
factors linearly through the image and extends to the whole space.
For vectors $c_x\in F^b$, one for each
block $x$, adding $c_x$ to the coordinates $z_{x,i}$ with $v_i(x,y)=1$ is a perturbation invisible to $y$
(\cref{lem:kernel}(b)): it adds $c_y$ to the demand and leaves the side information unchanged. Such a
perturbation splits into $d$ pieces selected by the restrictions of $y$ to the sets $\Odd i$, a
decodable linear encoder applied to the pieces of all $d2^k$ selections determines the perturbation
(\cref{prop:injective}), and the bound follows by counting dimensions. A linear encoder with
$b\,2^{k+1}$ symbols sums the demanded coordinates over classes of points with equal even
coordinates, since distinct points of a class differ on $\Odd0$. So the least linear length lies
between $b\,2^{k+1}/d$ and $b\,2^{k+1}$ (\cref{thm:main}(L)).
For one binary copy, \cref{thm:onecopy}
bounds arbitrary encoders: a decodable map into a finite set $A$ has $2^{k+1}+d\le d\card A$, and one
into $\Ft^\ell$ has $\logt(1+2^{k+1}/d)\le\ell$. Each fibre is an independent set in a Cayley graph
on $\Msg k\Ft$ generated by differences of messages that one receiver confuses, and a ratio bound
proved by Fourier analysis on the cube (\cref{lem:ratio}), with a lower bound on the character sums of its generators that reuses the
restrictions to odd offsets (\cref{lem:spectrum}), bounds each fibre. With part~(Q), the least bit
length $\mlen(k)$ of a decodable map therefore satisfies $\logt(1+2^{k+1}/d)\le\mlen(k)\le2k+2$, and
for every $\varepsilon>0$ and all large $k$, $2k+2\le(2+\varepsilon)\mlen(k)$
(\cref{cor:least-length}). For $d=3$, rounding the converse up to an integer gives two bits, attained
by a separate linear construction (\cref{thm:dim-three}), so $\mlen(1)=2$
(\cref{cor:least-length}(c)).

\paragraph{Comparison.} For every $b\ge1$, the ratio of the least linear length per copy to the
length $d+1$ of the binary quadratic broadcast, applied to each copy, is at least
$2^{k+1}/(d(d+1))=\sqrt{2u}/(\logt u\,(\logt u+1))$, which is of order $\sqrt u/(\ln u)^2$
(\cref{cor:copies}), and for one copy the linear bound $2^{k+1}/d$ exceeds $d+1$ exactly when
$k\ge7$ (\cref{thm:main}(L)(iii)). Over $F\ne\Ft$ symbols over different alphabets are compared, and
over an infinite field the bound is one on dimension. \Cref{tab:compare} sets these lengths beside separations on other instances.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}p{0.2\textwidth}p{0.2\textwidth}p{0.29\textwidth}p{0.23\textwidth}@{}}
\toprule
Source & Side information & Linear codes need & Unrestricted codes\\
\midrule
\cite[Theorem~1.1, p.~4]{LubetzkyStav2009} & graph on $n$ vertices & scalar over $\Ft$:
$n^{1-\varepsilon}$ bits & $n^\varepsilon$ bits\\
\cite[Theorem~1.2, p.~4]{LubetzkyStav2009} & graph on $n$ vertices & scalar over every field:
$\sqrt n$ symbols & $n^\varepsilon$ bits\\
\cite[Theorem~6.1, p.~15]{BlasiakKleinbergLubetzky2011} & hypergraph $G^{\bullet n}$ (Fano and
non-Fano) & vector-linear over finite fields: rate at least $(16+\varepsilon)^n$ for some $\varepsilon>0$ & broadcast rate $\beta(G^{\bullet n})=16^n$\\
\cite[Theorem~1, p.~6]{Mergen2026} & symmetric unicast graph on $n$ vertices & vector-linear over
all finite fields and block lengths: rate at least $n^{1-\varepsilon}\beta(G)$ & broadcast rate $\beta(G)$\\
\cite[Theorem~3, p.~5, Proposition~6, p.~7]{SharififarSadeghiAboutorab2021} & unicast, $26$
messages & over finite fields of characteristic two: rate $6$ not attained & rate $6$: binary
scalar, six transmissions, products of two messages\\
\cref{thm:main} & coordinates and differences of two coordinates, $u=2^d$ receivers & over every
field, $b$ copies, arbitrary decoders: at least $b2^{k+1}/d$ symbols & binary, one copy, $d+1$
quadratic forms\\
\bottomrule
\end{tabular}
\caption{Separations between linear and nonlinear codes. For the cited works the entries report
what the cited statement says; $\beta$ is the broadcast rate; in the first and second rows
$\varepsilon>0$ is arbitrary and $n$ is large, and in the fourth $\varepsilon>0$ is arbitrary and $n$
exceeds any given bound.}
\label{tab:compare}
\end{table}

\paragraph{Earlier work.} Lubetzky and Stav state that the graphs of their Theorem~1.1 disprove the
conjecture of Bar-Yossef et al.\ \cite[\S5, p.~15]{LubetzkyStav2009}; the graph $H$ on $2n$ vertices
in the proof of their Theorem~1.2 has a nonlinear code of length less than $3n^{\varepsilon/2}$ and
Shannon capacity at least $\sqrt{2n}$ \cite[\S3.1, p.~11]{LubetzkyStav2009}. Bukh and Cox prove that
the Shannon capacity of a graph is at most its fractional Haemers bound over every field and
attribute the first proof to Blasiak \cite[Theorem~1, p.~1]{BukhCox2019}, whose thesis proves a
polynomial gap between the broadcast rate and the linear coding rate for broadcasting with side
information \cite[abstract]{Blasiak2013}. Sharififar, Sadeghi and Aboutorab show that linear coding does not
attain the broadcast rate of a unicast instance with $36$ messages, combined from instances with
$10$ and $26$ messages \cite[Theorem~1, p.~3]{SharififarSadeghiAboutorab2021}; the second is the
instance of \cref{tab:compare}. For coded side information, Lee, Dimakis and Heath give the optimal
length of binary vector-linear codes with linear decoders as a min-rank \cite[(3) and Theorem~1,
p.~2]{LeeDimakisHeath2015}, and Byrne and Calderini that of $\F_q$-linear codes
\cite[Definition~III.8 and Lemma~III.9, p.~7]{ByrneCalderini2017}, where a linear code applies one
matrix to each column of the message matrix \cite[Definition~III.4, p.~5]{ByrneCalderini2017} and so
encodes each copy by itself. The contribution of this paper is an explicit family with binary
degree-two encoding, broadcast length $\logt u+1$, and a linear lower bound uniform in the field and
in the number of copies (\cref{thm:main}). Lubetzky and Stav ask for side-information graphs with a
near-linear gap between $\mathrm{minrk}_2$ and the optimal length \cite[\S5, p.~15]{LubetzkyStav2009};
their question concerns ordinary side-information graphs.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0107}{\texttt{B0107}} of the repository
\cite{clarelab2026math}, published by the author, and in the Lake
project \href{https://github.com/yifen9/math/tree/main/papers/P0044/lean}{\texttt{papers/P0044/lean}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{The instance and the two theorems}\label{sec:defs}

Throughout, $k$ is a natural number and $d=2k+1$. For $n\in\N$ we write $\nset n=\{j\in\N:j<n\}$, so
that $\nset 0$ is empty, and $F^n$ for the space of maps $\nset n\to F$. The receivers of the instance
are labelled by the binary vectors of length $d$, the messages are arranged in blocks indexed by these
vectors, and what a receiver knows about a block depends on how its label compares with the block label
on certain coordinates. Iverson brackets $\ind{\cdot}\in\{0,1\}$ are read in the ring in which the
formula lives.

\begin{definition}\label{def:instance}
Let $k\in\N$ and $d=2k+1$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{coordinates} are the elements of $C=\Zm d$, and the \emph{points} are the maps
$x\colon C\to\Ft$, written $x=(x_i)_{i\in C}$; they form the set $P=\Ft^C$. For a set $M$, a
\emph{message} over $M$ is a map $z\colon P\times C\to M$, written $z=(z_{x,i})$, with \emph{blocks}
$z_x=(z_{x,i})_{i\in C}$; the messages over $M$ form the set $\Msg kM$.
\item The \emph{odd offsets} of $i\in C$ form the set $\Odd i=\{i+1+2t : t\in\nset k\}\subseteq C$,
with $t$ read in $C$. The \emph{restriction} of $x\in P$ to $\Odd i$ is the vector
$\res xi\in\Ft^k$ with entries $(\res xi)_t=x_{i+1+2t}$ for $t\in\nset k$.
\item For $x,y\in P$ and $j\in C$, the \emph{agreement} is $a_j(x,y)=1+x_j+y_j\in\Ft$, and
$a(x,y)=(a_j(x,y))_{j\in C}$. For $i\in C$, the \emph{agreement product} is
$v_i(x,y)=\prod_{j\in\Odd i}a_j(x,y)$, and $v(x,y)=(v_i(x,y))_{i\in C}$.
\item Let $M$ be an additive commutative group and $y\in P$. The \emph{side information} of the
receiver $y$ on a message $z\in\Msg kM$ is the map $\side y(z)\colon P\times C\times C\to M$ with
\[
\side y(z)(x,i,j)=
\begin{cases}
z_{x,i} & \text{if } v_i(x,y)=0,\\
z_{x,i}-z_{x,j} & \text{if } v_i(x,y)\ne0 \text{ and } v_j(x,y)=1,\\
0 & \text{otherwise.}
\end{cases}
\]
The receiver $y$ \emph{demands} $z_{y,0}$.
\item Let $M$ be an additive commutative group and $A$ a set. A map $E\colon\Msg kM\to A$ is
\emph{decodable} if there is a map $D\colon P\times\SI M\times A\to M$ with
$D(y,\side y(z),E(z))=z_{y,0}$ for all $y\in P$ and all $z\in\Msg kM$.
\end{enumerate}
\end{definition}

The map $D$ of (e) is arbitrary, so decodability is zero-error decoding with no restriction on the
decoder; a map $E$ is called an encoder, and $E(z)$ its broadcast. There are $u=\card P=2^d$
receivers, one for each point, and a message over $\Ft$ has $du$ coordinates. On a block $x$ the
receiver $y$ sees the coordinates $z_{x,i}$ with $v_i(x,y)=0$, each repeated $d$ times, and the
differences $z_{x,i}-z_{x,j}$ of the coordinates with $v_i(x,y)=v_j(x,y)=1$, while the remaining
entries are zero; on its own block every agreement product is $1$, so it sees only differences there.
A map $g\in\Msg kM$ with $g_{x,i}=c_x$ for $v_i(x,y)=1$ and $g_{x,i}=0$ otherwise, for some
$c\colon P\to M$, we call a \emph{shift in the kernel of} $\side y$: adding it to a message does not
change what $y$ sees (\cref{lem:kernel}(b)).

Over $\Ft$ the receiver can undo such a shift up to one unknown element per block by reading its
observations against one coordinate of agreement product one. Fix $y\in P$. For $x\in P$ the
\emph{pivot} $\piv y(x)\in C$ is $0$ if $v_0(x,y)=1$; otherwise it is a fixed choice of $p\in C$
with $v_p(x,y)=1$ if such a $p$ exists, and $0$ if none exists. The \emph{representative map} is the
$\Ft$-linear map $\rep y\colon\SI{\Ft}\to\Msg k\Ft$ with $\rep y(s)_{x,i}=s(x,i,\piv y(x))$.

\begin{lemma}\label{lem:kernel}
Let $k\in\N$ and $y\in P$.
\begin{enumerate}[label=(\alph*)]
\item For all $x\in P$ and $i\in C$, $v_i(x,y)=\ind{\res xi=\res yi}$; in particular
$v_i(x,y)\in\{0,1\}$, $v_i(x,y)=1$ if and only if $\res xi=\res yi$, and $v_i(y,y)=1$.
\item Let $M$ be an additive commutative group. If $z,g\in\Msg kM$ and $c\colon P\to M$ satisfy
$g_{x,i}=c_x$ for $v_i(x,y)=1$ and $g_{x,i}=0$ otherwise, then $\side y(z+g)=\side y(z)$.
\item $\piv y(y)=0$, and for all $z\in\Msg k\Ft$, $x\in P$ and $i\in C$,
\[
z_{x,i}=\rep y\bigl(\side y(z)\bigr)_{x,i}+z_{x,\piv y(x)}\,v_i(x,y).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each agreement is $a_j(x,y)=\ind{x_j=y_j}$, a check over $\Ft^2$. The map $t\mapsto i+1+2t$ is
injective on $\nset k$, since $2t=2t'$ in $C$ with $2t,2t'<d$ gives $t=t'$, so
$v_i(x,y)=\prod_{t\in\nset k}\ind{x_{i+1+2t}=y_{i+1+2t}}=\ind{\res xi=\res yi}$. The other claims
follow.

(b) By (a) the entry at $(x,i,j)$ falls under one of the cases $v_i(x,y),v_j(x,y)\in\{0,1\}$, and
in these cases the entry of $\side y(z+g)$ is $z_{x,i}+0$, $(z_{x,i}+c_x)-(z_{x,j}+c_x)$ or $0$.

(c) $\piv y(y)=0$ because $v_0(y,y)=1$ by (a). Put $p=\piv y(x)$; the first term is
$\side y(z)(x,i,p)$. If $v_i(x,y)=0$, it is $z_{x,i}$ and the second term is $0$. If $v_i(x,y)=1$,
then $i$ witnesses a coordinate of agreement product one, so $v_p(x,y)=1$ by the choice of the
pivot, the first term is $z_{x,i}-z_{x,p}$, and adding $z_{x,p}$ gives $z_{x,i}$.
\end{proof}

For example, let $k=1$, $y=000$ and $x=001$, so that $x_2=1$ and $x_0=x_1=0$. Then $a(x,y)=(1,1,0)$,
$v(x,y)=(1,0,1)$ and $\piv y(x)=0$, and for every $z\in\Msg1\Ft$ the block $x$ of the representative
is $\rep y(\side y(z))_x=(0,\,z_{x,1},\,z_{x,2}+z_{x,0})$.

\begin{definition}\label{def:quadratic}
Let $k\in\N$. The \emph{cycle form} of $c,w\colon C\to\Ft$ is
$\cyc(c,w)=\sum_{i\in C}c_iw_iw_{i+1}$. Let $\Cst=C\sqcup\{\ast\}$. The \emph{quadratic broadcast}
is the map $\qb\colon\Msg k\Ft\to\Ft^{\Cst}$, $z\mapsto(\qb_o(z))_{o\in\Cst}$, with
\[
\qb_\ast(z)=\sum_{x\in P}\sum_{i\in C}(1+x_i)\,z_{x,i}z_{x,i+1},\qquad
\qb_i(z)=\sum_{x\in P}z_{x,i}z_{x,i+1}\quad(i\in C).
\]
\end{definition}

For each receiver $y$, the combination $\qb_\ast+\sum_iy_i\qb_i$ is invariant under the shifts in
the kernel of $\side y$ on the blocks $x\ne y$ and changes by the unknown shift on the block $y$
(\cref{sec:quad}). In parts (L)(i) and (L)(ii) of the following theorem a message carries $b$ copies over a field
$F$: it is an element of $\Msg k{F^b}$, $(z_{x,i})_c$ denotes the copy $c\in\nset b$ of the
coordinate $z_{x,i}\in F^b$, and a linear map $\Msg k{F^b}\to F^\ell$ may combine all copies of
all coordinates.

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=(\Alph*),align=left]
\item[(Q)] For every $k\in\N$ the following hold.
\begin{enumerate}[label=(\roman*)]
\item $\card{\Cst}=2k+2$.
\item For every $o\in\Cst$ there is a quadratic form $Q_o$ on the $\Ft$-vector space $\Msg k\Ft$
with $\qb_o(z)=Q_o(z)$ for all $z\in\Msg k\Ft$.
\item The map $\qb$ is decodable.
\item For every $y\in P$ there is an $\Ft$-linear map $R\colon\SI{\Ft}\to\Msg k\Ft$ such that for
all $z\in\Msg k\Ft$
\[
z_{y,0}=\qb_\ast(z)+\sum_{i\in C}y_i\,\qb_i(z)+\sum_{x\in P}\cyc\bigl(a(x,y),R(\side y(z))_x\bigr).
\]
\end{enumerate}
\item[(L)] Let $F$ be a field.
\begin{enumerate}[label=(\roman*)]
\item For all $k,b,\ell\in\N$, every decodable $F$-linear map $E\colon\Msg k{F^b}\to F^\ell$
satisfies $b\,2^{k+1}\le(2k+1)\ell$.
\item For all $k,b\in\N$ there is a decodable $F$-linear map $E\colon\Msg k{F^b}\to F^{b\,2^{k+1}}$.
\item For all $k,\ell\in\N$, every decodable $F$-linear map $E\colon\Msg kF\to F^\ell$ satisfies,
in $\R$,
\[
\frac{2^{k+1}}{(2k+1)(2k+2)}\le\frac{\ell}{2k+2},
\]
and $2k+2<\ell$ if $k\ge7$. For every $k\in\N$, with $u=2^d$ the number of receivers,
\[
\frac{2^{k+1}}{(2k+1)(2k+2)}=\frac{\sqrt{2u}}{\logt u\,(\logt u+1)},
\]
and $2k+2<2^{k+1}/(2k+1)$ if and only if $k\ge7$. Finally $2^{k+1}/((2k+1)(2k+2))\to\infty$ as
$k\to\infty$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:onecopy}
Let $k\in\N$. \textup{(a)} Every decodable map $E\colon\Msg k\Ft\to A$ to a finite set $A$ satisfies
$2^{k+1}+(2k+1)\le(2k+1)\card A$. \textup{(b)} For every $\ell\in\N$, every decodable map
$E\colon\Msg k\Ft\to\Ft^\ell$ satisfies $\logt\bigl(1+2^{k+1}/(2k+1)\bigr)\le\ell$.
\end{theorem}

For $k=0$ part (a) gives $\card A\ge3$, but every decodable map $E\colon\Msg0\Ft\to A$ to a finite
set $A$ satisfies $\card A\ge4$: as $\Odd0$ is empty and $C$ has one element, $\side y(z)=0$ for all
$y\in P$ and $z\in\Msg0\Ft$, so the decoder recovers both coordinates of $z$ from $E(z)$, and $E$ is
injective on the four messages.

Part (Q) of \cref{thm:main} is proved in \cref{sec:quad} and part (L) in \cref{sec:linear};
parts (a) and (b) of \cref{thm:onecopy} and \cref{thm:dim-three} are proved in \cref{sec:bound}.

\section{How the odd cycle isolates a demand}\label{sec:quad}

We seek, for each receiver, a linear combination of the broadcast bits whose contribution from a block
is invariant under its unknown shift unless the block belongs to that receiver. By
\cref{lem:kernel}(c) the receiver $y$ knows each block $z_x$ up to the shift by $e\,v(x,y)$ with an
unknown $e\in\Ft$, and on its own block $v(y,y)$ has all entries $1$ and $e=z_{y,0}$ is the demand.
This section shows that the cycle form $\cyc(a(x,y),\cdot)$ has the required property, as a
consequence of an identity over an arbitrary commutative ring, and then assembles $\qb$ and its
decoder.

\subsection*{The odd cycle identity}

For a commutative monoid $S$ and $c\colon C\to S$ put $\opr_i(c)=\prod_{t\in\nset k}c_{i+1+2t}$ for
$i\in C$ and $\opr(c)=(\opr_i(c))_{i\in C}$.

\begin{proposition}\label{prop:odd-cycle}
Let $S$ be a commutative ring, $k\in\N$ and $c,w\colon C\to S$, and write $\opr_i=\opr_i(c)$ for
$i\in C$. Then
\[
\sum_{i\in C}c_i\,(w_i+\opr_i)(w_{i+1}+\opr_{i+1})-\sum_{i\in C}c_i\,w_iw_{i+1}
=2\sum_{i\in C}c_i\,\opr_{i+1}\,w_i+(2k+1)\prod_{j\in C}c_j .
\]
\end{proposition}

\begin{proof}
For a commutative monoid $S$ and $f\colon C\to S$ the products $\opr_i(f)$ satisfy two rules. First,
for every $j\in C$,
\[
f(j-1)\,\opr_{j-1}(f)=f(j)\,\opr_{j+1}(f),
\]
because both sides equal $\prod_{t\in\nset{k+1}}f(j+2t)$: on the left
$\opr_{j-1}(f)=\prod_{t<k}f(j+2t)$ supplies the factors $t<k$, and $f(j-1)=f(j+2k)$, as $2k+1=0$ in
$C$, is the factor $t=k$; on the right $f(j)$ is the factor $t=0$ and
$\opr_{j+1}(f)=\prod_{t<k}f(j+2+2t)$ supplies the factors $t=1,\dots,k$. Second, for every $i\in C$,
\[
f(i)\,\opr_i(f)\,\opr_{i+1}(f)=\prod_{j\in C}f(j),
\]
because the left side is the product of $f(i+s)$ over $s=0$, the odd $s<2k+1$ and the positive even
$s<2k+1$, that is over $s\in\nset{2k+1}$, and $s\mapsto i+s$ maps $\nset{2k+1}$ bijectively onto $C$,
since natural numbers below $2k+1$ that are equal in $C$ are equal and both sets have $2k+1$
elements. Expanding each summand of the first sum gives
\[
\sum_i c_iw_iw_{i+1}+\sum_i c_i\opr_{i+1}w_i+\sum_i c_i\opr_iw_{i+1}+\sum_i c_i\opr_i\opr_{i+1}.
\]
In the third sum substitute $i=j-1$, a bijection of $C$; by the first rule for $f=c$ the summand
$c_{j-1}\opr_{j-1}w_j$ equals $c_j\opr_{j+1}w_j$, so the third sum equals the second. By the second
rule for $f=c$ every summand of the fourth sum equals $\prod_jc_j$, and $C$ has $2k+1$ elements, so
the fourth sum is $(2k+1)\prod_jc_j$. Subtracting $\sum_ic_iw_iw_{i+1}$ gives the claim.
\end{proof}

Over $\Ft$ the identity becomes a rule for shifting $w$ along $\opr(c)$. Let $c,w\colon C\to\Ft$ and
$e\in\Ft$. For $e=0$ nothing changes; for $e=1$, \cref{prop:odd-cycle} with $S=\Ft$ has $2=0$ and
$2k+1=1$. Hence
\[
\cyc\bigl(c,\,w+e\,\opr(c)\bigr)=\cyc(c,w)+e\prod_{j\in C}c_j .
\]
In the example after \cref{lem:kernel}, $\cyc(a(x,y),w)=w_0w_1+w_1w_2$ for every $w\colon C\to\Ft$.

\subsection*{The quadratic broadcast}

Since $a_i(x,y)=(1+x_i)+y_i$ is affine in $y$, the $d+1$ bits of $\qb$ serve all $2^d$ receivers at
once.

\begin{proof}[Proof of \cref{thm:main}(Q)]
Let $k\in\N$.

(i) $\card{\Cst}=\card C+1=(2k+1)+1=2k+2$.

(ii) Put $\bc(\ast,x,i)=1+x_i$ and $\bc(j,x,i)=\ind{i=j}$ for $j,i\in C$ and $x\in P$, and for
$o\in\Cst$ let $\Bil o(z,z')=\sum_{x\in P}\sum_{i\in C}\bc(o,x,i)\,z_{x,i}\,z'_{x,i+1}$, an
$\Ft$-bilinear form on $\Msg k\Ft$. Its diagonal $Q_o(z)=\Bil o(z,z)$ is a quadratic form, and
$Q_o=\qb_o$, since for $o=j\in C$ only $i=j$ contributes to the inner sum, also when $d=1$ and $i+1=i$.

(iv) Let $y\in P$ and take $R=\rep y$, which is $\Ft$-linear and depends only on $y$; let
$z\in\Msg k\Ft$. First, writing $a_i(x,y)=(1+x_i)+y_i$ in
$\cyc(a(x,y),z_x)=\sum_ia_i(x,y)z_{x,i}z_{x,i+1}$, distributing and interchanging the sums over $x$
and $i$ in the part with $y_i$ gives
\[
\sum_{x\in P}\cyc\bigl(a(x,y),z_x\bigr)=\qb_\ast(z)+\sum_{i\in C}y_i\,\qb_i(z).
\]
Next let $w=\rep y(\side y(z))$ and $e_x=z_{x,\piv y(x)}$ for $x\in P$. Since $t\mapsto i+1+2t$ is
injective on $\nset k$, $v_i(x,y)=\opr_i(a(x,y))$, so \cref{lem:kernel}(c) reads
$z_x=w_x+e_x\,\opr(a(x,y))$ in block form. The shift rule with $c=a(x,y)$ and
$\prod_{j\in C}a_j(x,y)=\ind{x=y}$ give, block by block,
\[
\cyc\bigl(a(x,y),z_x\bigr)=\cyc\bigl(a(x,y),w_x\bigr)+e_x\,\ind{x=y}.
\]
For $x\ne y$ the unknown shift $e_x$ disappears, and summing over $x$ leaves the single extra term
$e_y=z_{y,\piv y(y)}=z_{y,0}$, since $\piv y(y)=0$ by \cref{lem:kernel}(c). Comparing with the first
display, $\qb_\ast(z)+\sum_iy_i\qb_i(z)=\sum_x\cyc(a(x,y),w_x)+z_{y,0}$, and adding
$\sum_x\cyc(a(x,y),w_x)$ to both sides, using $2=0$ in $\Ft$, gives the formula of (iv).

(iii) Define $D\colon P\times\SI{\Ft}\times\Ft^{\Cst}\to\Ft$ by
\[
D(y,s,q)=q_\ast+\sum_{i\in C}y_i\,q_i+\sum_{x\in P}\cyc\bigl(a(x,y),\rep y(s)_x\bigr).
\]
By the formula of (iv) with $R=\rep y$, $D(y,\side y(z),\qb(z))=z_{y,0}$ for all $y$ and $z$, so
$\qb$ is decodable. For fixed $y$ the decoder is the sum of a linear function of the broadcast and a
quadratic function of the side information.
\end{proof}

\section{Linear broadcasts over every field}\label{sec:linear}

In this section $F$ is a field and $b\in\N$. We prove part (L) of \cref{thm:main}.

Fix a receiver $y$ and a map $c\colon P\to F^b$. By \cref{lem:kernel}(b), adding $c_x$ to every
coordinate $z_{x,i}$ with $v_i(x,y)=1$ does not change $\side y(z)$, while it adds $c_y$ to the
demand $z_{y,0}$, since $v_0(y,y)=1$ by \cref{lem:kernel}(a). The perturbation is invisible to
$y$, so only the broadcast can reveal $c_y$. By \cref{lem:kernel}(a) the condition $v_i(x,y)=1$
depends on $y$ only through the pattern $\res yi\in\Ft^k$, so the perturbation is a sum of $d$
pieces, one for each $i\in C$, each selected by the pair $(i,\res yi)$. There are $d2^k$ such pairs
in all, and the lower bound comes from showing that a decodable linear encoder, evaluated on the
pieces of all pairs, determines $c$.

For $i\in C$ and $\sigma\in\Ft^k$ let $\Sel_{i,\sigma}\colon(F^b)^P\to\Msg k{F^b}$ be the $F$-linear
map with $\Sel_{i,\sigma}(h)_{x,j}=h_x$ if $j=i$ and $\res xi=\sigma$, and
$\Sel_{i,\sigma}(h)_{x,j}=0$ otherwise. For an $F$-linear map $E\colon\Msg k{F^b}\to F^\ell$ let
$\SelMap E\colon(F^b)^P\to(F^\ell)^{C\times\Ft^k}$ be the $F$-linear map with
$\SelMap E(h)(i,\sigma)=E(\Sel_{i,\sigma}(h))$. The receiver $y$ uses the $d$ entries
$\SelMap E(h)(i,\res yi)$, $i\in C$, of the $d2^k$ entries of $\SelMap E(h)$.

\begin{proposition}\label{prop:injective}
Let $F$ be a field, let $k,b,\ell\in\N$, and let $E\colon\Msg k{F^b}\to F^\ell$ be a decodable
$F$-linear map. Then $\SelMap E$ is injective.
\end{proposition}

\begin{proof}
Let $D$ be a decoder for $E$. Since $\SelMap E$ is linear, it suffices to show that its kernel is
zero. Let $h\in(F^b)^P$ with $\SelMap E(h)=0$, fix $y\in P$, and put
$\delta=\sum_{i\in C}\Sel_{i,\res yi}(h)\in\Msg k{F^b}$.

First we compute $\delta$. For $x\in P$ and $j\in C$ the entry $\delta_{x,j}$ is the sum over $i\in C$
of $\Sel_{i,\res yi}(h)_{x,j}$, and the summand with index $i$ vanishes unless $i=j$. Hence
\[
\delta_{x,j}=\begin{cases}h_x&\text{if }\res xj=\res yj,\\0&\text{otherwise.}\end{cases}
\]
By \cref{lem:kernel}(a) the condition $\res xj=\res yj$ is equivalent to $v_j(x,y)=1$.

Next, by linearity of $E$,
$E(\delta)=\sum_{i\in C}E(\Sel_{i,\res yi}(h))=\sum_{i\in C}\SelMap E(h)(i,\res yi)=0$. By the
formula for $\delta$, \cref{lem:kernel}(b) applies to the messages $0$ and $g=\delta$ with $c=h$
and gives $\side y(\delta)=\side y(0+\delta)=\side y(0)$. Since $E(0)=0$, the decoder receives the
same arguments for $\delta$ and for $0$, and
\[
\delta_{y,0}=D\bigl(y,\side y(\delta),E(\delta)\bigr)=D\bigl(y,\side y(0),E(0)\bigr)=0_{y,0}=0.
\]
Finally $\res y0=\res y0$, so $\delta_{y,0}=h_y$ by the formula for $\delta$. Hence $h_y=0$. As $y$
was arbitrary, $h=0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(L)(i)]
Let $E\colon\Msg k{F^b}\to F^\ell$ be a decodable $F$-linear map. By \cref{prop:injective},
$\SelMap E$ is an injective linear map between finite-dimensional $F$-vector spaces, so the dimension
of its domain is at most that of its codomain. Since $\card P=2^{2k+1}$, $\card C=2k+1$ and $\card{\Ft^k}=2^k$, these
dimensions are $2^{2k+1}b$ and $(2k+1)2^k\ell$, so
\[
2^k\bigl(b\,2^{k+1}\bigr)=2^{2k+1}b\le(2k+1)2^k\ell=2^k\bigl((2k+1)\ell\bigr).
\]
Cancelling the positive factor $2^k$ gives $b\,2^{k+1}\le(2k+1)\ell$.
\end{proof}

For the upper bound the encoder uses only the coordinates $z_{x,0}$. For $x\in P$ write
$\evr x=(x_{2s})_{s\in\nset{k+1}}\in\Ft^{k+1}$, with $2s$ read in $C$, and for $t\in\Ft^{k+1}$
let the \emph{even class} $\ecl t$ be the set of $x\in P$ with $x_{2s}=t_s$ for all
$s\in\nset{k+1}$, so that $x\in\ecl{\evr x}$. The encoder sends one sum per even class and copy,
from which a receiver subtracts the coordinates $z_{x,0}$ of its classmates.

\begin{proof}[Proof of \cref{thm:main}(L)(ii)]
Let $\Ehat\colon\Msg k{F^b}\to F^{\Ft^{k+1}\times\nset b}$ be the map with
$\Ehat(z)(t,c)=\sum_{x\in\ecl t}(z_{x,0})_c$; it is $F$-linear, and its index set
$\Ft^{k+1}\times\nset b$ has $b\,2^{k+1}$ elements. Fix $y\in P$ and $z\in\Msg k{F^b}$, and let
$x\in\ecl{\evr y}$ with $x\ne y$. Then $x_j\ne y_j$ for some $j\in C$. Every element of $C$ is $2s$
with $s\in\nset{k+1}$ or $1+2t$ with $t\in\nset k$, and $x$ agrees with $y$ at the former, so
$j=1+2t$ with $t\in\nset k$. Since $v_0(x,y)=\prod_{t'\in\nset k}a_{1+2t'}(x,y)$ has the factor
$a_j(x,y)=\ind{x_j=y_j}=0$, we get $v_0(x,y)=0$ and $\side y(z)(x,0,0)=z_{x,0}$ by the first case
of the side information. As $y\in\ecl{\evr y}$, the map $D$ with
\[
D(y,s,e)_c=e(\evr y,c)-\sum_{x\in\ecl{\evr y}\setminus\{y\}}\bigl(s(x,0,0)\bigr)_c
\]
for $s\in\SI{(F^b)}$, $e\in F^{\Ft^{k+1}\times\nset b}$ and $c\in\nset b$ therefore gives
$D(y,\side y(z),\Ehat(z))_c=\sum_{x\in\ecl{\evr y}}(z_{x,0})_c
-\sum_{x\in\ecl{\evr y}\setminus\{y\}}(z_{x,0})_c=(z_{y,0})_c$, and $\Ehat$ is decodable.
A bijection $\theta$ from $\nset{b\,2^{k+1}}$ onto $\Ft^{k+1}\times\nset b$ gives the linear isomorphism
$w\mapsto w\circ \theta$ from $F^{\Ft^{k+1}\times\nset b}$ onto $F^{b\,2^{k+1}}$. The map $\Ehat$ followed
by it is decodable, with the decoder $D$ applied after $w\mapsto w\circ \theta^{-1}$.
\end{proof}

By \cref{thm:main}(Q)(i) the quadratic broadcast has $d+1=2k+2$ bits, the length with which part
(L)(iii) compares a linear encoder of one copy; over a field $F\ne\Ft$ the comparison is between
numbers of symbols over different alphabets.

\begin{proof}[Proof of \cref{thm:main}(L)(iii)]
Let $E\colon\Msg kF\to F^\ell$ be a decodable $F$-linear map with decoder $D$, and let
$\pi\colon\Msg k{F^1}\to\Msg kF$ be the linear map that takes the entry $0$ of every coordinate.
Each case of the side information commutes with $\pi$, so
$\side y(\pi(z))(x,i,j)=(\side y(z)(x,i,j))_0$, and $E\circ\pi$ is decodable with the decoder
whose single entry is $D(y,((s(x,i,j))_0)_{x,i,j},e)$. Part (L)(i) with $b=1$ gives
$2^{k+1}\le(2k+1)\ell$, and dividing by $(2k+1)(2k+2)$ gives the inequality. For $u=2^{2k+1}$ we
have $\logt u=2k+1$ and $\sqrt{2u}=2^{k+1}$, which gives the identity; the ratio $2^{k+1}/((2k+1)(2k+2))$ tends to infinity
because $(2k+1)(2k+2)\le4(k+1)^2$ and $(k+1)^2/2^{k+1}\to0$. The inequality $(2k+1)(2k+2)<2^{k+1}$
fails for $k\le6$, where the two sides are $2,12,30,56,90,132,182$ and $2,4,8,16,32,64,128$, holds
for $k=7$ as $240<256$, and passes from $n\ge7$ to $n+1$ because
$(2n+3)(2n+4)<2(2n+1)(2n+2)$. Dividing by $2k+1>0$, it is equivalent to $2k+2<2^{k+1}/(2k+1)$, which
therefore holds exactly when $k\ge7$, and then $2k+2<2^{k+1}/(2k+1)\le\ell$.
\end{proof}

For $b$ copies the quadratic broadcast is applied to each copy. For $z\in\Msg k{\Ft^b}$ and
$c\in\nset b$ let $z^{(c)}\in\Msg k\Ft$ be the copy $c$, $z^{(c)}_{x,i}=(z_{x,i})_c$, and let
$\qb^{(b)}$ be the map from $\Msg k{\Ft^b}$ to the maps $\nset b\to\Ft^{\Cst}$ with
$\qb^{(b)}(z)(c)=\qb(z^{(c)})$. For a field $F$ and $k,b\in\N$ let $\llin(F,k,b)$ be the least
$\ell\in\N$ for which there is a decodable $F$-linear map $\Msg k{F^b}\to F^\ell$; it exists by
\cref{thm:main}(L)(ii).

\begin{corollary}\label{cor:copies}
\begin{enumerate}[label=(\alph*)]
\item For all $k,b\in\N$, the set $\nset b\times\Cst$ has $b(2k+2)$ elements; for all $c\in\nset b$
and $o\in\Cst$ there is a quadratic form $Q$ on the $\Ft$-vector space $\Msg k{\Ft^b}$ with
$\qb^{(b)}(z)(c)_o=Q(z)$ for all $z$; and $\qb^{(b)}$ is decodable.
\item Let $F$ be a field, $k\in\N$, $b\ge1$ and $u=2^{2k+1}$. Then, in $\R$,
\[
\frac{b\,2^{k+1}}{2k+1}\le\llin(F,k,b),\qquad
\frac{2^{k+1}}{(2k+1)(2k+2)}\le\frac{\llin(F,k,b)}{b\,(2k+2)},\qquad
\frac{2^{k+1}}{(2k+1)(2k+2)}=\frac{\sqrt{2u}}{\logt u\,(\logt u+1)}.
\]
\item For every $k\ge1$, with $u=2^{2k+1}$ and $\kappa=\sqrt2\,(\ln2)^2$,
\[
\frac34\,\kappa\,\frac{\sqrt u}{(\ln u)^2}\le\frac{2^{k+1}}{(2k+1)(2k+2)}\le\kappa\,\frac{\sqrt u}{(\ln u)^2},
\]
and $2^{k+1}/((2k+1)(2k+2))=\Theta\bigl(\sqrt{2^{2k+1}}/(\ln 2^{2k+1})^2\bigr)$ as $k\to\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The count is \cref{thm:main}(Q)(i). The entry $(c,o)$ is the quadratic form $Q_o$ of
\cref{thm:main}(Q)(ii) composed with the linear map $z\mapsto z^{(c)}$. Each case of the side
information commutes with taking copy $c$, so $\side y(z^{(c)})(x,i,j)=(\side y(z)(x,i,j))_c$, and if
$D$ is a decoder for $\qb$, the map whose entry $c$ is $D(y,((s(x,i,j))_c)_{x,i,j},e(c))$ is a decoder
for $\qb^{(b)}$.

(b) Part (L)(i) of \cref{thm:main} for a decodable map of length $\llin(F,k,b)$ gives
$b\,2^{k+1}\le(2k+1)\llin(F,k,b)$; dividing by $2k+1$, and by $(2k+1)b(2k+2)>0$, gives the two
inequalities, and the identity is that of \cref{thm:main}(L)(iii).

(c) We have $\ln u=(2k+1)\ln2$ and $\sqrt u=\sqrt2\,2^k$, so $\kappa\sqrt u/(\ln u)^2=2^{k+1}/(2k+1)^2$,
and the middle term equals this times $(2k+1)/(2k+2)$, which lies in $[3/4,1]$ for $k\ge1$. The two
bounds give the $\Theta$ relation.
\end{proof}

\section{A converse for arbitrary one-copy encoders and dimension three}\label{sec:bound}

This section proves parts (a) and (b) of \cref{thm:onecopy} and, at its end, \cref{thm:dim-three}.
As in the functional index coding of Gupta and Rajan, where the confusion graph is a Cayley graph and
decodable encoders are its colourings \cite[Proposition~2, p.~5, and Lemmas~1--2, p.~6]{GuptaRajan2016},
we bound the fibres of a decodable map $E\colon\Msg k\Ft\to A$. Fix a receiver $y$. A vector that is
constant on the coordinates $i$ with $v_i(x,y)=1$ of each block $x$ and zero elsewhere lies in the
kernel of $\side y$ (\cref{lem:kernel}(b)); if its constant on the block $y$ is $1$, adding it to a
message changes the demand $z_{y,0}$, so the two messages receive different broadcasts. Hence every
fibre $E^{-1}(a)$ is an independent set in a Cayley graph on $\Msg k\Ft=\Ft^{P\times C}$, and the
fibres cover all $N=2^{du}$ messages. We bound one fibre by a ratio bound.

\paragraph{Characters.} For a finite set $\iota$ we write $\Ft^\iota$ for the maps $\iota\to\Ft$. The
sign character $\chr\colon\Ft\to\R$ is $\chr(0)=1$, $\chr(1)=-1$; it satisfies
$\chr(a+b)=\chr(a)\chr(b)$, so the sign of a finite sum is the product of the signs. For
$\xi,g\in\Ft^\iota$ put $\pair\xi g=\sum_{j\in\iota}\xi_jg_j\in\Ft$ and
$\chr_\xi(g)=\chr(\pair\xi g)$. Then $\chr_\xi(g+h)=\chr_\xi(g)\chr_\xi(h)$ and
$\chr_0(g)=\chr_\xi(0)=1$. We call $\xi$ a frequency.

\begin{lemma}\label{lem:ratio}
Let $\iota$ and $T$ be finite sets, let $g\colon T\to\Ft^\iota$, $\tau\mapsto g_\tau$, be a family,
and let $c\in\R$ with $c\ge0$ be such that $\sum_{\tau\in T}\chr_\xi(g_\tau)\ge-c$ for every
$\xi\in\Ft^\iota$ with $\xi\ne0$. Let $I\subseteq\Ft^\iota$ be a set such that $z+g_\tau\notin I$ for
all $z\in I$ and all $\tau\in T$. Then
\[
\card I\,\bigl(\card T+c\bigr)\le c\,2^{\card\iota}.
\]
\end{lemma}

\Cref{lem:ratio} is a form of Hoffman's ratio bound \cite[Theorem~1, p.~2]{Haemers2021}, for a Cayley
graph on $\Ft^\iota$ whose generators may repeat.

\begin{proof}
Put $\widehat I(\xi)=\sum_{z\in I}\chr_\xi(z)$ and $S(\xi)=\sum_{\tau\in T}\chr_\xi(g_\tau)$. Expanding
$\prod_{j\in\iota}(\chr(0)+\chr(h_j))$ gives $\sum_\xi\chr_\xi(h)=2^{\card\iota}\ind{h=0}$, so by
multiplicativity $\sum_\xi \widehat I(\xi)^2\chr_\xi(h)=2^{\card\iota}\card{\{(z,w)\in I\times I : z+w=h\}}$
for $h\in\Ft^\iota$. This is $0$ for $h=g_\tau$, since $w=z+g_\tau\notin I$, and $2^{\card\iota}\card I$
for $h=0$. Summing the first over $\tau$ gives $\sum_\xi \widehat I(\xi)^2S(\xi)=0$, and the second gives
$\sum_{\xi\ne0}\widehat I(\xi)^2=2^{\card\iota}\card I-\card I^2$. Separating $\xi=0$, where $\widehat I(0)=\card I$ and
$S(0)=\card T$, and using $S(\xi)\ge-c$ for $\xi\ne0$,
\[
0=\card I^2\card T+\sum_{\xi\ne0}\widehat I(\xi)^2S(\xi)\ge\card I^2\card T-c\bigl(2^{\card\iota}\card I-\card I^2\bigr),
\]
that is, $\card I\bigl(\card I(\card T+c)-c2^{\card\iota}\bigr)\le0$. If $I$ is empty the claim holds
as $c\ge0$; otherwise divide by $\card I>0$.
\end{proof}

We apply \cref{lem:ratio} with $\iota=P\times C$, so that
$\pair\xi z=\sum_{x\in P}\sum_{i\in C}\xi(x,i)z_{x,i}$ for $z\in\Msg k\Ft$. For $y\in P$ and
$\varepsilon\in\Ft^P$ let $\varepsilon^y\in\Ft^P$ agree with $\varepsilon$ outside $y$ and satisfy
$\varepsilon^y(y)=1$, and let $\kv y\varepsilon\in\Msg k\Ft$ be
\[
\kv y\varepsilon(x,i)=\varepsilon^y(x)\,v_i(x,y)\qquad(x\in P,\ i\in C).
\]
The index set is $T=P\times\Ft^P$. We retain all choices of $\varepsilon$, including the overwritten
coordinate and coordinates multiplying zero vectors. These multiplicities are allowed in
\cref{lem:ratio} and give a product over all blocks.

\paragraph{Rows.} For $\xi\colon P\times C\to\Ft$ and $x,y\in P$ the \emph{row value} is
$\rowv\xi(y,x)=\sum_{i\in C}\xi(x,i)\,v_i(x,y)\in\Ft$, and the set of \emph{indicator rows} of $\xi$ is
\[
\IR(\xi)=\{y\in P : \rowv\xi(y,y)=1\text{ and }\rowv\xi(y,x)=0\text{ for all }x\in P\text{ with }x\ne y\},
\]
and $Z(\xi)$ is the set of $y\in P$ with $\rowv\xi(y,x)=0$ for all $x\in P$.

\begin{lemma}\label{lem:spectrum}
Let $k\in\N$ and $\xi\colon P\times C\to\Ft$.
\begin{enumerate}[label=(\alph*)]
\item $\card{\IR(\xi)}\le(2k+1)\,2^k$.
\item $\displaystyle\sum_{(y,\varepsilon)\in P\times\Ft^P}\chr_\xi(\kv y\varepsilon)=2^{\card P}\bigl(\card{Z(\xi)}-\card{\IR(\xi)}\bigr)$.
\item $\displaystyle\sum_{(y,\varepsilon)\in P\times\Ft^P}\chr_\xi(\kv y\varepsilon)\ge-2^{\card P}\,(2k+1)\,2^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $J=\IR(\xi)$ and let $B$ be the matrix over $\Ft$ with rows indexed by $C\times\Ft^k$,
columns indexed by $J$, and entries $B_{(i,\sigma),x}=\xi(x,i)$ if $\res xi=\sigma$ and $0$ otherwise.
Let $h\in\Ft^J$ with $Bh=0$ and $y\in J$. As $y$ is an indicator row, $\rowv\xi(y,x)=\ind{x=y}$ for
$x\in J$, and $v_i(x,y)=\ind{\res xi=\res yi}$ by \cref{lem:kernel}(a); interchanging the sums,
\[
h_y=\sum_{x\in J}\rowv\xi(y,x)\,h_x=\sum_{i\in C}\ \sum_{\substack{x\in J\\ \res xi=\res yi}}\xi(x,i)\,h_x
=\sum_{i\in C}(Bh)_{(i,\res yi)}=0 .
\]
So the linear map $h\mapsto Bh$ is injective, and
$\card J=\dim\Ft^J\le\dim\Ft^{C\times\Ft^k}=(2k+1)\,2^k$.

(b) Fix $y\in P$. Since $\pair\xi{\kv y\varepsilon}=\sum_{x\in P}\varepsilon^y(x)\rowv\xi(y,x)$, the
character is a product over the blocks, and summing over $\varepsilon\in\Ft^P$ and expanding a
product of sums gives
\[
\sum_{\varepsilon\in\Ft^P}\chr_\xi(\kv y\varepsilon)
=\prod_{x\in P}\ \sum_{e\in\Ft}\chr\bigl(\gamma_x(e)\,\rowv\xi(y,x)\bigr),
\qquad \gamma_y(e)=1,\ \gamma_x(e)=e\ (x\ne y),
\]
since $\varepsilon^y(x)=\gamma_x(\varepsilon(x))$ for all $x\in P$.
The factor of $x=y$ is $2\chr(\rowv\xi(y,y))$, and the factor of $x\ne y$ is $2$ if
$\rowv\xi(y,x)=0$ and $0$ if $\rowv\xi(y,x)=1$, as a nonzero element of $\Ft$ is $1$. So the
product is $0$ if $\rowv\xi(y,x)=1$ for some $x\ne y$; otherwise it is $2^{\card P}$ if
$\rowv\xi(y,y)=0$, that is, $y\in Z(\xi)$, and $-2^{\card P}$ if $\rowv\xi(y,y)=1$, that is,
$y\in\IR(\xi)$. Summing over $y\in P$ gives (b).

(c) By (b) the sum is at least $-2^{\card P}\card{\IR(\xi)}$, and (a) gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:onecopy}]
(a) Let $D$ be a decoder for $E$, let $a\in A$ and $I=E^{-1}(a)$, and let $z\in I$, $y\in P$ and
$\varepsilon\in\Ft^P$. Since $v_i(x,y)\in\{0,1\}$, the vector $\kv y\varepsilon$ is constant
$\varepsilon^y(x)$ on the coordinates $i$ with $v_i(x,y)=1$ of each block $x$ and zero elsewhere, so
$\side y(z+\kv y\varepsilon)=\side y(z)$ by \cref{lem:kernel}(b), while
$(z+\kv y\varepsilon)_{y,0}=z_{y,0}+1$ as $v_0(y,y)=1$ (\cref{lem:kernel}(a)). If
$E(z+\kv y\varepsilon)=E(z)$, applying $D$ gives $z_{y,0}+1=z_{y,0}$, which is false; hence
$z+\kv y\varepsilon\notin I$. \Cref{lem:ratio} with $\iota=P\times C$, $T=P\times\Ft^P$,
$g_{(y,\varepsilon)}=\kv y\varepsilon$ and $c=2^{\card P}(2k+1)2^k\ge0$, the hypothesis being
\cref{lem:spectrum}(c), gives $\card I\,(\card T+c)\le cN$. As
$\card T=\card P\,2^{\card P}=2^k2^{k+1}2^{\card P}$, dividing by $2^{\card P}2^k>0$ gives
\[
\card{E^{-1}(a)}\le\frac{N\,(2k+1)}{2^{k+1}+(2k+1)} .
\]
The fibres $E^{-1}(a)$, $a\in A$, partition the $N$ messages, so summing over the finitely many
$a\in A$ gives $N\le\card A\,N(2k+1)/(2^{k+1}+(2k+1))$, and cancelling $N>0$ gives (a).

(b) The set $\Ft^\ell$ has $2^\ell$ elements, so (a) gives $2^{k+1}+(2k+1)\le(2k+1)2^\ell$, that is,
$1+2^{k+1}/(2k+1)\le2^\ell$. Both sides are positive and $\logt$ is increasing on the positive reals,
so $\logt\bigl(1+2^{k+1}/(2k+1)\bigr)\le\ell$.
\end{proof}

\paragraph{Dimension three.} Let $k=1$, so $d=3$ and $\Odd i=\{i+1\}$; by \cref{lem:kernel}(a),
$v_i(x,y)=\ind{x_{i+1}=y_{i+1}}=1+x_{i+1}+y_{i+1}$. For $x\in P$ and
$j\in C$ put
\[
\maj(x)=x_0x_1+x_1x_2+x_2x_0\in\Ft,\qquad \lc(x,j)=\ind{x_j=x_{j+2}}\in\Ft,
\]
where $j+2=j-1$ in $C$, and let the \emph{majority broadcast} be the $\Ft$-linear map
$\Emaj\colon\Msg 1\Ft\to\Ft^2$ with
\[
\Emaj(z)_g=\sum_{x\in P}\sum_{j\in C}\ind{\maj(x)=g}\,\lc(x,j)\,z_{x,j}\qquad(g\in\Ft),
\]
the two coordinates of $\Ft^2$ being indexed by $g\in\Ft$.

\begin{theorem}\label{thm:dim-three}
There is a decodable $\Ft$-linear map $E\colon\Msg 1\Ft\to\Ft^2$.
\end{theorem}

\begin{proof}
We show that $\Emaj$ is decodable. First, let $x,y\in P$ with $\maj(x)=\maj(y)$; we show
$\sum_{j\in C}\lc(x,j)\,v_j(x,y)=\ind{x=y}$. Replacing $x$ and $y$ by $x+111$ and $y+111$ changes
neither $\lc(x,\cdot)$ nor $v(x,y)$, and $\maj(x+111)=\maj(x)+1$, so we may assume
$\maj(x)=\maj(y)=0$, that is, $x,y\in\{000,100,010,001\}$. For $x=000$ all three values $\lc(x,j)$ are $1$, and
$\sum_{j\in C}(1+y_{j+1})$ is $1$ for $y=000$ and $0$ for the other three labels. If $x$ has its
single $1$ at position $r$, the only nonzero value $\lc(x,j)$ is at $j=r-1$, and $v_{r-1}(x,y)=1+x_r+y_r=y_r$,
which on these four labels is $\ind{x=y}$.

Next, $\Emaj$ and $\side y$ are $\Ft$-linear, so it suffices that $\side y(z)=0$ and $\Emaj(z)=0$
imply $z_{y,0}=0$ for every $y\in P$: a decoder may return the demand of a message chosen with the
observed pair $(\side y(z),\Emaj(z))$, and two messages with the same pair differ by a message with
both observations zero, since $\side y(z-z')=\side y(z)-\side y(z')$. Let $\side y(z)=0$ and
$\Emaj(z)=0$. As $\rep y$ is linear, \cref{lem:kernel}(c) gives $z_{x,j}=z_{x,\piv y(x)}\,v_j(x,y)$
for all $x\in P$ and $j\in C$. In the coordinate $g=\maj(y)$ of $\Emaj(z)$, a block $x$ with
$\maj(x)\ne\maj(y)$ contributes nothing, and by the first step a block $x$ with $\maj(x)=\maj(y)$
contributes
\[
\sum_{j\in C}\lc(x,j)\,z_{x,j}=z_{x,\piv y(x)}\sum_{j\in C}\lc(x,j)\,v_j(x,y)
=\ind{x=y}\,z_{x,\piv y(x)}.
\]
Only the block $x=y$ survives, and $\piv y(y)=0$ (\cref{lem:kernel}(c)), so
$0=\Emaj(z)_{\maj(y)}=z_{y,0}$.
\end{proof}

For general $k\in\N$, the length $2k+2$ of the quadratic broadcast compares with the least one-copy length as follows.

\begin{corollary}\label{cor:least-length}
For $k\in\N$ let $\mlen(k)$ be the least $\ell\in\N$ for which there is a decodable map
$E\colon\Msg k\Ft\to\Ft^\ell$.
\begin{enumerate}[label=(\alph*)]
\item For every $k\in\N$ there is a decodable map $E\colon\Msg k\Ft\to\Ft^{\mlen(k)}$, and
$\logt\bigl(1+2^{k+1}/(2k+1)\bigr)\le\mlen(k)\le2k+2$.
\item For every real $\varepsilon>0$ there is $k_0\in\N$ with $2k+2\le(2+\varepsilon)\,\mlen(k)$ for
all $k\ge k_0$.
\item $\mlen(1)=2$, and there is a decodable $\Ft$-linear map $E\colon\Msg1\Ft\to\Ft^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $E$ is decodable with decoder $D$ and $f\colon A\to B$, $h\colon B\to A$ satisfy $h\circ f=\mathrm{id}$,
then $f\circ E$ is decodable with the decoder $(y,s,e)\mapsto D(y,s,h(e))$. Applied to the decodable
map $\qb$ of \cref{thm:main}(Q)(iii) and $f(w)=w\circ\sigma^{-1}$, $h(w')=w'\circ\sigma$ for a
bijection $\sigma\colon\Cst\to\nset{2k+2}$, which exists as $\card{\Cst}=2k+2$
(\cref{thm:main}(Q)(i)), this gives a decodable map
$\Msg k\Ft\to\Ft^{2k+2}$. So the set of lengths with a decodable map contains $2k+2$, its least
element $\mlen(k)$ belongs to it and is at most $2k+2$, and \cref{thm:onecopy}(b) applied to a
decodable map of length $\mlen(k)$ gives the lower bound.

(b) First, $(2+\varepsilon)\logt(2k+1)\le\varepsilon(k+1)$ for all large $k$: with
$c=\varepsilon\ln2/(2(2+\varepsilon))>0$ we have $\ln t\le ct$ for all large real $t$, so
$(2+\varepsilon)\ln(2k+1)\le\tfrac12\varepsilon\ln2\,(2k+1)\le\varepsilon(k+1)\ln2$. Next, as $\logt$
is strictly increasing, (a) gives
$(k+1)-\logt(2k+1)=\logt\bigl(2^{k+1}/(2k+1)\bigr)<\logt\bigl(1+2^{k+1}/(2k+1)\bigr)\le\mlen(k)$.
Multiplying by $2+\varepsilon$ and inserting the first estimate, for all large $k$
\[
2k+2=(2+\varepsilon)(k+1)-\varepsilon(k+1)\le(2+\varepsilon)\bigl((k+1)-\logt(2k+1)\bigr)
<(2+\varepsilon)\,\mlen(k).
\]

(c) \Cref{thm:dim-three} gives the linear map and $\mlen(1)\le2$. If $\mlen(1)\le1$, then (a) at
$k=1$, where $1+2^2/3=7/3$, gives $\logt(7/3)\le1=\logt2$, hence $7/3\le2$, which is false.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $F$ be a field and $k,b\ge1$. What is $\llin(F,k,b)$ (\cref{sec:linear})? By
\cref{thm:main}(L) it lies between $b2^{k+1}/d$ and $b2^{k+1}$.
\item Does $\mlen(k)/k$ converge as $k\to\infty$, and if so, to what limit? By
\cref{cor:least-length}(a), $\logt(1+2^{k+1}/d)\le\mlen(k)\le2k+2$.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\defbibnote{pages}{Page numbers in citations of a work with an arXiv identifier refer to the arXiv
version given in its entry.}
\printbibliography[prenote=pages]

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:main,thm:onecopy,lem:spectrum,cor:copies,cor:least-length} they are declarations of batch
\texttt{B0107} of \cite{clarelab2026math} together with
declarations of the Lake project \texttt{papers/P0044/lean} of \cite{li2026math}, and for all other
numbered statements they are declarations of batch \texttt{B0107}. Part~(Q) of \cref{thm:main} is the
statement \texttt{R0248} of that batch; part~(L)(i) of \cref{thm:main}, together with the map
$\Ehat$ defined in the proof of (L)(ii), its formula and its decodability, is the statement
\texttt{R0250}; and \cref{thm:onecopy}
together with \cref{thm:dim-three} is the statement \texttt{R0249}. A path such as \texttt{B0107/Statements/Main.lean}
denotes the file \path{batches/B0107/B0107/Statements/Main.lean} of \cite{clarelab2026math} at
commit \href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of
the tag \texttt{B0107}, and the names in it are relative to the namespace \texttt{B0107}. A path such
as \texttt{P0044/Theorems.lean} denotes the file \path{papers/P0044/lean/P0044/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0044}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{def:instance}] \path{Coordinate}, \path{Point}, \path{Message}, \path{oddOffsets}, \path{agreement}, \path{agreementProduct}, \path{sideInformation}, \path{Decodable}, \path{oddOffsetRestriction}, in \path{B0107/Statements/Main.lean}, \path{B0107/Basic/Values.lean}
\item[\cref{lem:kernel}] \path{agreementProduct_eq}, \path{agreementProduct_eq_one_iff}, \path{agreementProduct_eq_zero_or_one}, \path{agreementProduct_self}, \path{agreement_eq}, \path{agreementProduct_eq_prod}, \path{oddOffsets_injOn}, \path{prod_oddOffsets}, \path{sideInformation_add}, \path{eq_representative_add}, \path{pivot}, \path{representative}, \path{agreementProduct_pivot}, \path{pivot_self}, in \path{B0107/Basic/Values.lean}, \path{B0107/Basic/Coordinates.lean}, \path{B0107/SideInformation.lean}
\item[\cref{def:quadratic}] \path{cycleForm}, \path{quadraticBroadcast}, in \path{B0107/Statements/Main.lean}
\item[\cref{thm:main}] \path{thm_quadratic_broadcast}, \path{thm_linear_length_bounds}, \path{Statements.QuadraticBroadcast}, \path{Statements.LinearLengthBounds}, \path{Statements.LinearLowerBound}, \path{Statements.LinearUpperBound}, \path{quadratic_broadcast}, \path{linear_lower_bound}, \path{linear_upper_bound}, \path{R0248}, \path{R0250}, \path{exists_linear_decodable}, \path{cor_linear_one_copy}, \path{cor_linear_ratio}, \path{copyMap}, \path{sideInformation_copyMap}, \path{quadratic_lt_iff}, \path{cor_linear_exceeds_iff}, \path{cor_linear_longer}, \path{cor_ratio_tendsto}, \path{cor_ratio_receivers}, \path{decodable_comp}, in \path{P0044/Theorems.lean}, \path{B0107/Statements/Main.lean}, \path{B0107/QuadraticCode.lean}, \path{B0107/LinearCodes.lean}, \path{B0107/Verify.lean}, \path{P0044/Linear.lean}, \path{P0044/Transfer.lean}
\item[\cref{thm:onecopy}] \path{thm_one_copy_lower_bound}, \path{Statements.OneCopyLowerBound}, \path{Statements.GeneralLowerBound}, \path{general_lower_bound}, \path{R0249}, in \path{P0044/Theorems.lean}, \path{B0107/Statements/Main.lean}, \path{B0107/CodeLowerBound.lean}, \path{B0107/Verify.lean}
\item[\cref{prop:odd-cycle}] \path{odd_cycle_identity}, \path{prod_shift}, \path{prod_range_odd_even}, \path{prod_range_add_eq_prod}, \path{prod_cycle}, \path{two_mul_add_one_eq_zero}, \path{natCast_inj_of_lt}, in \path{B0107/Basic/Identity.lean}, \path{B0107/Basic/Coordinates.lean}
\item[\cref{prop:injective}] \path{oddOffsetMap_injective}, \path{oddOffsetSelection}, \path{oddOffsetMap}, \path{sum_oddOffsetSelection}, in \path{B0107/LinearCodes.lean}
\item[\cref{cor:copies}] \path{cor_quadratic_copies}, \path{copiesBroadcast}, \path{copyProjection}, \path{sideInformation_copy}, \path{cor_ratio_per_copy}, \path{minLinear}, \path{cor_minLinear}, \path{cor_ratio_receivers}, \path{sqrt_log_scale}, \path{ratio_order_bounds}, \path{cor_ratio_order}, \path{quadratic_broadcast}, \path{linear_lower_bound}, in \path{P0044/Theorems.lean}, \path{P0044/Linear.lean}, \path{B0107/QuadraticCode.lean}, \path{B0107/LinearCodes.lean}
\item[\cref{lem:ratio}] \path{card_mul_le_of_independent}, \path{signCharacter}, \path{pairing}, \path{character}, \path{sum_character}, \path{sum_sq_mul_character}, in \path{B0107/RatioBound.lean}
\item[\cref{lem:spectrum}] \path{card_indicatorRows_le}, \path{rowValue}, \path{indicatorRows}, \path{spectrum_lower_bound}, \path{kernelVector}, \path{character_step}, \path{sum_character_step}, \path{row_lower_bound}, \path{zmod_two_eq_one_of_ne_zero}, \path{spectrum_eq}, \path{row_sum_eq}, in \path{B0107/CodeLowerBound.lean}, \path{B0107/Basic/Values.lean}, \path{P0044/Fibre.lean}
\item[\cref{thm:dim-three}] \path{linear_broadcast_dimension_three}, \path{Statements.LinearBroadcastDimensionThree}, \path{R0249}, in \path{B0107/DimensionThree.lean}, \path{B0107/Statements/Main.lean}, \path{B0107/Verify.lean}
\item[\cref{cor:least-length}] \path{minBits}, \path{exists_decodable_bits}, \path{minBits_spec}, \path{minBits_le}, \path{le_minBits}, \path{cor_minBits_bounds}, \path{cor_bits_strict}, \path{minBits_strict}, \path{eventually_logb_le}, \path{cor_minBits_ratio}, \path{cor_minBits_one}, \path{decodable_comp}, \path{code_lower_bound_bits}, \path{quadratic_broadcast}, \path{linear_broadcast_dimension_three}, in \path{P0044/Bits.lean}, \path{P0044/Transfer.lean}, \path{B0107/CodeLowerBound.lean}, \path{B0107/QuadraticCode.lean}, \path{B0107/DimensionThree.lean}
\end{itemize}
\end{small}

\end{document}